\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array,tikz,placeins}
\usetikzlibrary{patterns}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={The spherical zone-inradius conjecture holds for up to four zones},pdfauthor={Dave Goel}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\definecolor{prior}{HTML}{D8EEDB}
\definecolor{added}{HTML}{25704D}
\definecolor{unresolved}{HTML}{D8D8D8}
\title[The spherical zone--inradius conjecture]{The spherical zone--inradius conjecture holds for up to four zones}
\author{Dave Goel}
\date{}
\begin{document}
\maketitle
\begin{center}
\vspace{-.8\baselineskip}
\footnotesize First version: December 11, 2026. This version: December 11, 2026.
\end{center}
\begin{abstract}
If equatorial zones cover the unit sphere, the sum of their angular widths is at least a half-turn. The zone--inradius conjecture asks whether the same bound holds for an incomplete covering when one adds the inradius of each uncovered component. We prove this inequality for up to four zones of arbitrary widths in every dimension. We also prove it for any number of zones when the complement has at most two antipodal pairs of components. The proof reduces a hypothetical four-zone counterexample to a special arrangement on the two-sphere and then deletes a narrowest zone.
\end{abstract}

\section{Introduction}
A single equatorial band of angular width $2\beta$ leaves two polar caps when $0<\beta<\pi/2$. Each cap has angular radius $\pi/2-\beta$, so the width and the two radii add up to exactly $\pi$. With several bands the remaining regions can have quite different shapes. If we inscribe a largest cap in each remaining region, do their radii sum to at least the difference between $\pi$ and the total width? We call this the \emph{zone--inradius conjecture}. We follow the formulation in the 2024 survey of Bezdek and L\'angi \cite[\S2.3, Conjecture~2]{BL}.\footnote{Polyanskii's March 2021 preprint \cite[p.~5]{P} credits Maxim Didid just before \href{https://arxiv.org/pdf/2006.02192v2\#page=5}{Conjecture~8}. A single zone violates the printed bound $2\pi$ for the full widths plus all component inradii. The survey gives the sharp bound $\pi$.}

Let $S^{d-1}$ be the unit sphere in $\mathbb R^d$, $d\ge2$. For a unit vector $u$, the closed \emph{zone} with pole $u$ and angular half-width $\beta$ consists of the points $x$ with $|u\cdot x|\le\sin\beta$. The inradius of an open component is the supremum of the radii of its inscribed open spherical balls. Complementary components occur in antipodal pairs with equal inradii. We count one inradius per pair and write $L=\pi/2$.
\begin{theorem}\label{thm:main}
For $1\le n\le4$ zones of half-widths $0<\beta_i\le L$ in $S^{d-1}$, let $r_1,\ldots,r_m$ be the inradii of the complementary component pairs. Then
\begin{equation}\label{eq:bound}
\Phi:=\sum_{i=1}^n\beta_i+\sum_{k=1}^m r_k\ \ge\ L.
\end{equation}
For arbitrary $n\ge1$, the same inequality holds whenever $m\le2$.
\end{theorem}
Doubling \eqref{eq:bound} adds the full widths and the inradii of \emph{all} complementary components, with lower bound $\pi$. The sum over components is zero for a covering. In this case \eqref{eq:bound} is the zone theorem of Jiang and Polyanskii \cite{JP}, answering a question of Fejes T\'oth \cite{FT}. For one antipodal pair, Polyanskii's enclosure theorem \cite[Theorem~5]{P} puts all zones inside a single zone of half-width $\sum_i\beta_i$ whenever that sum is less than $L$. Its two polar caps lie in distinct complementary components, giving \eqref{eq:bound}. Figure~\ref{fig:scope} and Table~\ref{tab:scope} show the two extensions. At zero width the closed chambers cover the sphere. For $d\ge3$ the inradii of all these chambers sum to at least $\pi$ by Bezdek and Schneider \cite{BS}. On the circle the sum is $\pi$, half the circumference.

\clearpage
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.87cm,y=.53cm,font=\small]
\foreach \off/\ttl in {0/Before,6.8/After}{
\begin{scope}[xshift=\off cm]
\node[font=\bfseries] at (2.25,4.9) {\ttl};
\fill[prior] (0,0) rectangle (4.5,2);
\fill[unresolved] (0,2) rectangle (4.5,4);
\fill[pattern=north east lines,pattern color=black!36] (0,2) rectangle (4.5,4);
\ifdim\off pt>0pt
 \fill[added] (0,2) rectangle (4.5,3);
 \fill[added] (0,3) rectangle (3,4);
\fi
\draw (0,0) rectangle (4.5,4);
\foreach \v in {1,2,3} {\draw[white] (0,\v)--(4.5,\v);}
\foreach \v in {1.5,3} {\draw[white] (\v,0)--(\v,4);}
\foreach \x/\s in {.75/3,2.25/4,3.75/{5+}} {\node at (\x,-.5) {\s};}
\foreach \y/\s in {.5/0,1.5/1,2.5/2,3.5/{3+}} {\node[anchor=east] at (-.05,\y) {\s};}
\node at (2.25,-1.3) {number of zones};
\end{scope}}
\node[rotate=90] at (-1.35,2) {antipodal pairs};
\foreach \x/\col/\txt in {0/prior/{Previously proved},4/added/{Proved here},7.5/unresolved/{General case open}}{
\filldraw[fill=\col,draw=black!50] (\x,-2.7) rectangle ++(.35,.5);
\ifdim\x pt>7pt \fill[pattern=north east lines,pattern color=black!36] (\x,-2.7) rectangle ++(.35,.5);\fi
\node[anchor=west] at (\x+.4,-2.45) {\txt};}
\end{tikzpicture}
\caption{Coverage of the zone--inradius inequality by number of zones and number of complementary pairs, for arbitrary poles and positive widths. The lowest row is the covering theorem and the next follows from the enclosure theorem. The dark region adds the cases of three and four zones and extends the two-pair bound across the last column. A plus sign includes all larger counts. The comparison starts at three zones because any two poles already lie in a plane.}\label{fig:scope}
\end{figure}
\begin{table}[h]\centering\small
\caption{Width and inradius bounds for arbitrary arrangements.}\label{tab:scope}
\begin{tabular}{@{}p{.45\linewidth}@{\hspace{.05\linewidth}}p{.45\linewidth}@{}}
\toprule
Before (elementary and published cases) & After (this paper)\\ \midrule
\emph{Elementary.} Coplanar poles reduce to measuring arcs on a circle. This includes all families of one or two zones. &
Up to four zones satisfy the bound in every dimension, for arbitrary poles and positive half-widths.\\[4pt]
\emph{Published.} A covering has total width at least $\pi$ by \cite{JP}. For one pair and total half-width below $\pi/2$, enclosure supplies two polar caps \cite{P}. &
With two pairs, the four component inradii sum to at least the deficit in the full widths, for any number of zones.\\ \bottomrule
\end{tabular}
\end{table}

\subsection*{Outline of the proof}
Section~\ref{sec:part1} settles the case of at most two pairs by following the outward normals around an intersection of disks. In Section~\ref{sec:selection} we increase every half-width by the same amount. Each surviving inradius decreases by that amount. At a hypothetical violating minimum chosen with the fewest surviving pairs, this forces fewer pairs than zones. It settles the three-zone case and leaves only four zones with three pairs.

Section~\ref{sec:part2} excludes four independent poles. On $S^2$ four further antipodal pairs of chambers shrink to points when contact with the zone boundaries is allowed. In Section~\ref{sec:part3} we choose one point from each pair to form a tetrahedron. Sections~\ref{sec:part4} and~\ref{sec:part5} show that a narrowest zone is slack at two of the three surviving inballs. Deleting that zone reduces the problem to three zones.

\section{Cells, cuts, and the case of at most two live pairs}\label{sec:part1}

Write $u_1,\ldots,u_n$ for the zone poles and $e=(e_1,\ldots,e_n)\in\{-1,1\}^n$ for a choice of orientations. Throughout the proof $\beta_i$ denotes a half-width and $B=\sum_i\beta_i$ their sum. It suffices to consider $B<L$. Write $d(x,v)=\arccos(x\cdot v)$. We call each uncovered component a \emph{cell}. Its largest inscribed open ball is an \emph{inball}. For a sign vector $e$, the cell is specified by $e_i u_i\cdot x>\sin\beta_i$ for all $i$. It is an intersection of open caps of radii at most $L$, hence connected when nonempty (normalize a positive convex combination of two of its points). Distinct signs give distinct components. Define
\[
 R_e=\min_{x\in S^{d-1}}\max_i\{d(x,e_i u_i)+\beta_i\},\qquad h_e=L-R_e .
\]
Indeed the signed angular clearance from the $i$th wall is $L-d(x,e_i u_i)-\beta_i$. An open ball fits when its radius is at most every clearance. Thus the contribution from $e$ is $(h_e)_+=\max(h_e,0)$; call the pair \emph{live} when $h_e>0$ and a \emph{ghost} when $h_e=0$. Sum over signs modulo simultaneous reversal. These formulas continue to hold at zero half-widths. They give continuity in poles and half-widths because each change in $R_e$ is at most $\max_i(d(u_i,u'_i)+|\beta_i-\beta'_i|)$. We use closed fitting balls against the closed inequalities; their interiors give the same positive radii in the open cells.

\begin{lemma}[Cutting an inball]\label{lem:cut}
If a cell with inradius $r$ is cut by a zone of half-width $b$, its two child radii $r_+,r_-$ (zero allowed) satisfy $r\le b+r_++r_-$.
\end{lemma}
\begin{proof}
Take a fitting ball of radius $r\le L$ and let $s$ be its center’s signed latitude from the cutting equator. The positive child has inradius at least
\[
 \max\{0,\min(r,L-b,(r+s-b)/2)\}.
\]
An empty child has inradius zero. When the bound is positive, a ball of that radius $t$ fits in the old ball and the positive cap if its center lies within $r-t$ of the old center and within $L-b-t$ of the positive pole. These two distance allowances sum to at least their separation $L-s$, so the shorter joining arc supplies a center (choose any joining semicircle for antipodes). The negative side uses $-s$. Before clipping, the two half-sums add to $r-b$. If either positive half-sum clips at $r$ or $L-b$, that contribution alone is at least $r-b$; otherwise taking positive parts only increases the sum. Distinct child signs in a fixed parent remain distinct pairs once any parent sign is fixed. In particular deleting a zero-width zone cannot increase $\Phi$ when at least one other zone remains.

\end{proof}

\subsection*{Merging}
We give the signed merging argument of Polyanskii \cite[Lemma~4]{P}, keeping track of the complementary cells. Put $w_i=\sin(\beta_i)u_i$. Call a family merge-free if for every nonempty subset $J$ and all choices of signs on it,
\[
           \left|\sum_{i\in J}e_i w_i\right|\le\sin\left(\sum_{i\in J}\beta_i\right).
\]
If this fails, choose a minimal violating subset. Set $\alpha=\sum_J\beta_i$, $w=\sum_J e_iw_i$, $t=|w|$, $z=w/t$. Then $t\ge\sin\alpha$ and $|w-e_iw_i|\le\sin(\alpha-\beta_i)$. For positive half-widths these conditions suffice for a merge even at equality. For $s_i=\sin\beta_i$ and $\eta_i=\alpha-\beta_i$,
\[
 t^2+s_i^2-\sin^2\eta_i-2t s_i\cos\eta_i
     =(t-\sin\alpha)(t-\sin(2\beta_i-\alpha))\ge0 .
\]
Expanding $|w-e_iw_i|^2$ now gives $d(z,e_i u_i)\le\eta_i$. Each open side of $Z(z,\alpha)$ lies in the corresponding open side of all the original zones in $J$, by the triangle inequality. Replacing $J$ by this zone preserves $B$, and injects the new cells into containing old cells, compatibly with reversal. Neither $m$ nor $\Phi$ increases. Iteration ends because a violating subset has at least two indices.

An additional pair version will be useful. If $d(u_i,\pm u_j)\le\beta_i+\beta_j$, the oriented poles admit a point on their joining arc within $\beta_j$ of $u_i$ and $\beta_i$ of $\pm u_j$. When the oriented poles coincide, take $z=u_i$ directly. The same open-side argument merges the pair at half-width $\beta_i+\beta_j$. This includes exact touching. At a failure with the smallest possible $n$, all these pair distances therefore exceed $\beta_i+\beta_j$.

\subsection*{The ball intersection}
We prove $\Phi\ge L$ for any number of positive-width zones with $m\le2$. By merging we may assume merge-freeness. For every sign vector let $v_e=\sum_i e_iw_i$. Following the translated-ball construction in Polyanskii's proof of Theorem~5 \cite[p.~4]{P}, consider the intersection
\[
 K=\bigcap_e\{y\in\mathbb R^d:|y+v_e|\le1\}.
\] Since $|v_e|\le\sin B<1$, the origin is strictly interior to all the balls. Put
\[
 N_e=\{p\in S^{d-1}:p-v_e\in K\}.
\]
Flipping the signs indexed by $J$ replaces $v_e$ by $v_e-2a$, where $a=\sum_{j\in J}e_jw_j$. The corresponding inequality $|p-2a|\le1$ gives $p\cdot a\ge|a|^2$. In particular, singletons give $e_i u_i\cdot p\ge\sin\beta_i$. The interior of $N_e$ satisfies the singleton inequalities strictly because at equality the linear functional has nonzero spherical gradient. Every facet $N_e$ of positive interior thus contributes to a different live cell, and its inradius is bounded by the cell inradius. If signs gave the same $v_e$, both opposite singleton inequalities at a differing index would be required, so such duplicates have empty facet.

Let $\mathcal A$ be the set of $v_e$ with positive-interior facets. It is antipodal and has cardinality at most $2m$. Its balls alone cut out $K$. To see this, discard redundant balls down to an irredundant subfamily, treating identical centers once. For each remaining ball there is a point in the intersection of the others outside it. The segment from the common strict interior point to that point crosses its sphere while all the other retained inequalities are strict. A relatively open sphere patch there therefore lies in the original intersection $K$. Its center is in $\mathcal A$. This also shows $\mathcal A\ne\varnothing$ and excludes $m=0$ under $B<L$. The zero center cannot be active: the inequalities from a nonzero pair of opposite centers force $|y|^2\le1-|v|^2$ throughout $K$. A nonzero center exists since the generators are nonzero.

It remains to estimate the sizes of these facets. We use $m\le2$ only to bound the dimension of the span of the active centers.
\begin{lemma}[Planar active centers]\label{lem:opening}
Let a merge-free family of positive half-widths have $B<L$. If its active centers span a space of dimension at most two, then $\Phi\ge L$. This hypothesis holds whenever $m\le2$.
\end{lemma}
\begin{proof}
There are at most $m$ antipodal pairs of active centers. When their span is a line, only its two extremes $\pm v$ can be active, since a strict convex combination of distinct centers has strictly smaller squared distance to every test point than the corresponding average of squared distances. Then $N_v=\{p:p\cdot v\ge|v|^2\}$ and has radius $\arccos |v|\ge L-B$, as required.

If the span is a plane $\Pi$, let $C=S^{d-1}\cap\Pi$. Each active facet is an intersection of caps centered on $C$: for another active $v'$, use $a=(v-v')/2$ in $p\cdot a\ge |a|^2$. Nonzero such $a$ give caps of radius less than $L$. Projecting a feasible center onto $\Pi$ and normalizing increases its scalar products with all these cap poles, so it preserves any fitting radius. For a center on $C$ containment of a ball in each cap is determined on $C$ by the distance to its pole. The facet trace is a single arc (intersect arcs of length less than $\pi$ with common interior), of length twice the facet inradius.

In $\Pi$, the boundary of $K\cap\Pi$ consists of the corresponding positive-length unit-circle arcs translated by $-v$. As the boundary runs once counterclockwise, its outward unit normal traverses each facet trace, jumping at corners across the intervening normal intervals. The total angle is $2\pi$: each normal direction supports a planar convex body, and the contact point moves in cyclic order; circular arcs have no flat segments. Between arcs of $v,v'$ meeting at $y$, the corner angle between $y+v$ and $y+v'$ is $2\arcsin(|v-v'|/2)$. By merge-freeness this is at most twice the sum of half-widths on indices flipped between the signs of $v$ and $v'$, and is less than $\pi$.

For each $i$ the function $p\mapsto p\cdot u_i$ on $C$ is a sinusoid. Its signed value is at least $\sin\beta_i>0$ throughout each positive-length facet trace, forcing amplitude strictly above that level and strict clearance in the interior of the arc. Its two antipodal zero directions thus lie in corner intervals and each changes the sign exactly once. No corner interval contains both. Each $\beta_i$ thus appears twice in the sums over flipped indices. The corner angles total at most $4B$. The sum of the facet-trace lengths is at least $2\pi-4B$. Dividing by two gives the sum of all facet inradii, bounded above by twice the sum of complementary inradii counted in pairs. This proves $\Phi\ge L$.
\end{proof}

\section{Selection of a minimizing counterexample}\label{sec:selection}
Suppose the theorem fails, taking the least such $n\le4$. A bound proved for fewer positive-width zones also holds when some of their half-widths are zero, by the continuity already proved. We can work in ambient dimension four. A positive-radius witness projects onto the span of its poles and normalizes to a unit witness of at least the same clearance, since all its signed scalar products are positive. Thus isometric embedding or compression leaves all positive parts unchanged. A rank-one family is nested up to signs and reduces to one zone. In rank two intersect with the spanning circle: zones cover length at most $4B$ and the complementary antipodal arcs have total length $4\sum r_k$, proving the inequality directly.

Choose a global minimum on the compact space $(S^3)^n\times[0,L]^n$, and among minima choose one with the fewest live pairs. The minimum is below $L$. No half-width $\beta_i$ reaches $L$ or vanishes, by the cut inequality and minimality of $n$ (one zone has $\beta+r=L$). No pair is mergeable, including touching pairs. We have $m\ge3$. If $m\ge n$, increase all half-widths from $\beta_i$ to $\beta_i+s$. Every signed clearance falls by exactly $s$. Up to the first loss of a live pair, at $s_*=\min_k r_k$, we have
\[
 \Phi(s)=B+ns+\sum_{k=1}^m(r_k-s)=\Phi(0)+(n-m)s.
\]
This entire variation is admissible since $\beta_i+s\le B+ns\le B+ms_*\le\Phi(0)<L$. If $m>n$ we contradict minimality, and if $m=n$ we reach a minimum with fewer live pairs. Consequently $3\le m<n\le4$: the theorem for all $n\le3$ is established, and the only candidate has $n=4,m=3$.

\subsection*{Equal widening on a tetrahedral arrangement}
To see how several pairs can disappear at once, take the four poles at the vertices of a regular tetrahedron on $S^2$, with equal half-width $b$. At zero width the seven antipodal chamber pairs consist of four triangles and three quadrilaterals. Put $t=\arcsin(1/3)$ and $q=\arcsin(1/\sqrt3)$. The triangular sign opposite $u_i$ has center $-u_i$ and clearance $t$: the three other poles have scalar product $1/3$ there, and their average has norm $1/3$. For a two-against-two sign the center bisects the two positive poles. All four signed scalar products there are $1/\sqrt3$, which is also the norm of the average of the four signed poles. These averages certify optimality. Widening subtracts $b$ from every signed clearance, whence
\[
 \Phi(b)=4b+4(t-b)_++3(q-b)_+.
\]
At the minimum along this family, $\Phi(t)=t+3q=L+q$ because $\cos(2q)=1/3$. The triangles disappear precisely there (Figure~\ref{fig:example}). Thus $n=4,m=3$ really can occur at a minimum along a family of equal half-widths, even though this minimum is strictly above $L$. To rule out a violating minimum we shall also vary the poles.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=8cm,y=1.0cm,font=\small]
\pgfmathsetmacro{\tm}{rad(asin(1/3))}
\pgfmathsetmacro{\qm}{rad(asin(1/sqrt(3)))}
\draw[->] (0,0)--(.87,0) node[right] {half-width $b$};
\draw[->] (0,0)--(0,3.65) node[above] {sum $\Phi(b)$};
\draw[densely dashed] (0,{pi/2})--(.82,{pi/2});
\node[left] at (0,{pi/2}) {$\pi/2$};
\draw[thick] (0,{4*\tm+3*\qm})--(\tm,{\tm+3*\qm})--(\qm,{4*\qm})--(.82,{4*.82});
\foreach \xx/\yy/\lab in {\tm/{\tm+3*\qm}/t,\qm/{4*\qm}/q}{
\draw[densely dotted] (\xx,0)--(\xx,{\yy});
\fill (\xx,{\yy}) circle (1.8pt);
\node[below] at (\xx,0) {$\lab$};}
\node[below left] at (0,0) {$0$};
\node at (.14,3.23) {$m=7$};
\node at (.47,2.68) {$m=3$};
\node at (.72,3.48) {$m=0$};
\end{tikzpicture}
\caption{Four equally wide zones with tetrahedral poles. Both axes measure radians, and $m$ counts antipodal pairs of gaps. At $t$ the four triangular pairs disappear and the slope of $\Phi$ changes from $-3$ to $1$. The remaining three pairs disappear at $q$, after which the slope is $4$. The dashed line is the lower bound from Theorem~\ref{thm:main}.}\label{fig:example}
\end{figure}
\FloatBarrier
\section{Contact certificates and exclusion of four independent poles}\label{sec:part2}

At a maximizing center $x$ of a live pair or a ghost, set $r=h_e\ge0$ and $\delta_i=\beta_i+r$. At our violating candidate $0<\delta_i<L$ for every $i$ since $\beta_i+r\le\Phi<L$. An active or \emph{tight} wall satisfies $e_i u_i\cdot x=\sin\delta_i$. Its unit tangent towards the signed pole is
\[
 n_i=\frac{e_i u_i-\sin\delta_i\,x}{\cos\delta_i}.
\]
There are weights $\lambda_i\ge0$, summing to one, supported on tight walls with $\sum\lambda_i n_i=0$. Otherwise the convex hull of the active tangents omits zero; its closest point to zero has strictly positive dot product with all of them. Moving the center in that direction improves every tight clearance, and the others stay slack. We call such weights a certificate. Multiplying out shows that $\sum_i (\lambda_i/\cos\delta_i)e_i u_i$ is a positive multiple of $x$ (its radial component is $\sum\lambda_i\tan\delta_i>0$). Conversely a positive radial combination of tight poles certifies the optimum even after removing all walls outside its support: improvement would give a dot product with that combination larger than its norm. The optimal feasible point at that radius is unique by equality in Cauchy–Schwarz.

\begin{lemma}[Gram variation]\label{lem:gram}
At the selected four-zone minimum, the four poles are linearly dependent.
\end{lemma}
\begin{proof}
Suppose the four poles are independent, with positive definite Gram matrix $G$. Any nearby symmetric unit-diagonal positive definite matrix is realizable by four unit poles in $\mathbb R^4$ (for instance by triangular factorization). For each live or ghost sign pair $s$ choose one center and certificate, normalizing coefficients $a_{si}\ge0$ so $\sum_i a_{si}e_{si}u_i=x_s$. Let $b_{si}=e_{si}a_{si}$, $r_s=h_s$ and $f_s(t)=\sum_i a_{si}\sin(\beta_i+t)$. Then $f_s(r_s)=1$, $f'_s(r_s)>0$ and $b_s^TGb_s=1$.

At a nearby Gram matrix $G'$, testing the combination at the new maximizing center gives $f_s(h_s(G'))\le\sqrt{b_s^TG'b_s}$; all the angles remain on the increasing branch. Thus $U_s(G')=f_s^{-1}(\sqrt{b_s^TG'b_s})$ is a smooth upper bound touching the margin at $G$. Signs of negative clearance retain negative clearance by continuity. The sum of these upper bounds on live rows and their positive parts on ghost rows has a local minimum at $G$, since it dominates the true sum with equality there.

All zero-diagonal symmetric directions are allowed. In a direction $H$ the derivative of a smooth row is $b_s^T H b_s/(2f'_s(r_s))$. Taking positive parts on ghost rows gives a directional derivative equal to the maximum of the pairings with $H$ of matrices $\sum_s p_s b_s b_s^T$, where $p_s=\tau_s/(2f'_s(r_s))$, $\tau_s=1$ on live rows and $\tau_s\in[0,1]$ on ghosts. The projections of these matrices onto off-diagonal entries form a compact convex set containing zero: otherwise separation gives a direction with negative maximum, contradicting local minimality. Fix a selection giving
\[
       \sum_s p_s b_s b_s^T=\operatorname{diag}(D_i).
\]
Discard rows of zero weight and columns with $D_i=0$, which vanish on all retained rows. The remaining matrix $O_{si}=\sqrt{p_s}b_{si}/\sqrt{D_i}$ has orthonormal columns. Taking the trace against $G$ gives $\sum D_i=\sum p_s>0$. The vectors $X_i=\sqrt{D_i}$ and $Y_s=\sqrt{p_s}$ satisfy
\[
        Y_s=\sum_i |O_{si}|\sin(\beta_i+r_s)X_i,\qquad |X|=|Y|.
\]
By Cauchy--Schwarz, $Y_s^2\le |X|^2\sum_i O_{si}^2\sin^2(\beta_i+r_s)$. Summing over $s$ and using $|Y|^2=|X|^2>0$ gives
\[
             1\le\sum_{si}O_{si}^2\sin^2(\beta_i+r_s).
\]

We need to use each half-width and each positive radius at most once in order to bound a sum of angles by $\Phi$. This is what a matching between columns (walls) and rows (sign pairs) accomplishes. The array $O_{si}^2$ is a convex combination of incidence matrices of such matchings. We include the short Birkhoff--von Neumann argument. Its column sums equal one, and row sums are at most one by orthogonal projection. Pad with columns to make a square array, filling the row deficits into unit-sum extra columns successively. A square array with all row and column sums one has a permutation of positive entries: every set of rows has at least that many neighboring columns, by the sum bounds. To prove the matching assertion by induction, first split off any proper nonempty row set achieving equality, match it to its neighbors, and use the same neighborhood inequality on the complementary problem. If there is no such set, assign any positive entry of the first row and delete its column; every remaining set still has enough neighbors. The one-row case is immediate. Subtract the smallest selected entry times the permutation matrix and renormalize the remainder if nonzero. Each step removes a positive entry, proving the convex decomposition; deleting the extra columns yields partial matchings.

Along any such matching, the sum of the angles $\beta_i+r_s$ is at most $\Phi$, since each half-width and each positive radius occurs at most once. For $a,b\ge0$ with $a+b\le L$, $\sin^2(a+b)-\sin^2a-\sin^2b=2\sin a\sin b\cos(a+b)\ge0$. Hence the matching sum of squared sines is at most $\sin^2\Phi<1$. Averaging contradicts the previous lower bound. This excludes rank four.
\end{proof}
We henceforth use the actual rank-three span, preserving all positive radii and the minimizing property for variations in that space.

\subsection*{No two-wall certificate}
This observation applies before imposing any particular ghost pattern. A one-wall optimum would have $\beta_i+r=L$. If two walls certify a live four-zone cell, its full inball is an optimal ball in the base cell of just those two zones and survives both other zones. Let $R$ be the radius of a representative of the other projective sign pair for the two base walls (take zero if absent). For $R>0$, let $y$ be the center of a base inball of radius $R$. Apply the three-zone inequality from Section~\ref{sec:selection} to the two remaining zones and the auxiliary zone of pole $y$ and half-width $L-R$. The two sides of the auxiliary zone are this inball and its antipode. Each cell cut out by the two remaining zones inside the inball centered at $y$ lies in the corresponding original child. These children represent distinct antipodal pairs because their base signs are fixed. Subtracting $L-R$ shows that the two remaining half-widths and these child inradii sum to at least $R$. If $R=0$ this holds immediately. The surviving first ball and the two-zone inequality now give $\Phi\ge L$. Hence every live certificate at our candidate needs at least three walls.

\section{Four ghost triangles and their face equations}\label{sec:part3}

\begin{lemma}\label{lem:ghosts}
The selected minimum has at least four antipodal sign pairs of zero clearance.
\end{lemma}
\begin{proof}
For a live cell or ghost and small perturbations of the half-widths, all optimizing centers lie in the common open hemispheres about its signed poles: their distances are at most $R_e-\min_i\beta_i<L$ at the initial half-widths and the same holds nearby by continuity. In these hemispheres $d(x,v)$ is geodesically convex. Indeed on a unit-speed great circle, $v\cdot x=\cos d$ has second derivative $-\cos d$, so $d''=\cot(d)(1-(d')^2)\ge0$ away from the pole. At the pole the distance has an upward corner. The inequality is strict along any nonconstant geodesic whose great circle omits the pole. Taking geodesic interpolants of minimizing centers shows that $R_e$ is locally convex in the half-widths (each wall cost is jointly convex along the interpolants). Any certificate $\lambda$ gives the supporting inequality $R_e(\beta+z)\ge R_e(\beta)+\lambda\cdot z$ locally: the weighted sum of the old wall costs has zero tangential gradient at the old center and is convex on the common hemispheres. Apply it to the new center. Tight costs are smooth at the old center, as $0<\delta_i<L$.

Choose one certificate $\mu_g$ per ghost and write $V$ for the subspace perpendicular to every $\mu_g$. On each sufficiently short line segment in direction $z\in V$ through the minimizing half-widths all ghosts stay nonlive by that supporting inequality. Other signs retain their status. There $\Phi=B+\sum_{\rm live}(L-R_e)$ is concave. On each such segment the interior minimum forces $\Phi$ to be constant. Each convex summand $R_e$ is therefore affine on that segment.

For a live cell in rank three choose a minimal certificate. It has exactly three positive entries: from any convex combination of more than three tangent vectors in a plane, vary coefficients along an affine dependence, preserving the combination and their sum, until one vanishes. A minimal triple is noncollinear in the tangent plane. Its signed poles cannot lie in a two-dimensional linear space, since the center is their positive combination and their tangent projections would then be collinear, allowing a smaller certificate.

On an affine segment of $R_e$, take optimizing centers at opposite nearby endpoints and form their geodesic midpoint. By convexity every wall cost there is at most the average of the two endpoint optima. By affinity of $R_e$, this average equals the optimum at the middle half-widths. The middle center is unique by the radial certificate. If the centers differ, the distance to at least one of the three supported poles is strictly convex on their joining geodesic, while every other supported distance is convex. The weighted average of the supported costs at the midpoint would be strictly less than the average of the endpoint optima, contradicting affinity. The endpoint centers therefore coincide with the middle center. All three supported walls stay tight at both ends: equality of the weighted midpoint costs and the endpoint bounds forces equality on each positive coefficient. It follows that $z_i=z_j$ on the support triple $I$.

Write $\mathbf b_i$ for the $i$th coordinate vector. The two-dimensional span of the differences $\mathbf b_i-\mathbf b_j$ on $I$ belongs to the zero-sum part of $\operatorname{span}\{\mu_g\}$. With $g$ ghosts the latter has dimension at most $g-1$ if $g>0$, since every $\mu_g$ sums to one; if there are no ghosts the span is zero. Hence $g\ge3$. If $g=3$, this difference space is the entire zero-sum part. The three chosen live triples must all equal the same $I$ (two different triples have different difference spaces). Write $o$ for the omitted index. The difference of any two ghost certificates has sum zero and is therefore supported on $I$. Thus the three certificates have the same $o$ entry, say $q$. We have $q<1$: a one-wall ghost is impossible since its tight distance $L-\beta_i$ is strictly positive and strictly less than $L$, so its single tangent is nonzero.

For each live sign $e$, the enclosing radius $R_e$ has slope $\lambda\cdot z$ in direction $z\in V$, by the supporting inequality in both directions on an affine segment. Its inradius $L-R_e$ therefore has slope $-\lambda\cdot z$. Writing $\mathbf1=(1,1,1,1)$, constancy gives $\mathbf1-\sum_{\rm live}\lambda\in\operatorname{span}\{\mu_g\}$. Its coordinate sum is one because there are four walls and three live pairs. Thus any representation by the $\mu_g$ has coefficient sum one, making its $o$ entry $q$. In fact its $o$ entry is one, since all chosen live triples omit $o$. This contradiction gives $g\ge4$.
\end{proof}

\subsection*{Which signs can be ghosts?}
In the projective sphere four central planes in rank three make at most seven unthickened chambers. On the sphere the first great circle makes two regions, and circle number $j$ adds at most $2(j-1)$ regions by its arcs between intersections. Equality for four requires no coincident circles or triple concurrent intersection: order a dependent triple first to get a strict loss. Every live or ghost witness has strictly its stated unthickened signs since all half-widths are positive. Thus $m+g=7$, $g=4$, and every triple of poles is independent. Orient the unique pole dependence to have all coefficients positive. Then $(++++)$ modulo reversal is the unique missing projective sign.

Put $v_i=u_i/\sin\beta_i$. At a ghost center $c$ the signed wall inequalities are $e_i v_i\cdot c\ge1$. A radial certificate expresses $c$ as a nonnegative combination of at most three tight signed $v_i$ (use the tangent-plane reduction above); dotting with $c$ makes its coefficients sum to one. Any closed-unit-ball point satisfying just these supporting inequalities has $c\cdot x\ge1$, hence equals $c$. Flipping an omitted wall therefore gives no closed feasible point, even at zero clearance. The flipped sign is neither live nor of zero clearance. All seven projective signs realized by the central planes have already been accounted for by the three live pairs and the four ghosts. The flipped sign must therefore be the missing eighth sign. Two omitted walls would give two different missing projective signs by flipping them separately, so the support has exactly three walls. It follows that the four ghosts have signs $(-+++)$ and its three permutations, with all three off-index walls supporting. The three two-versus-two signs are live. We refer to these cells by the shape of their unthickened chambers, the \emph{quadrilaterals}.

Normalize the positive dependence $\sum p_i v_i=0$ by $\sum p_i=1$. Let $c_i$ be the unique maximizing center for the ghost sign vector whose only negative entry is $i$. The three tight off-index walls and the dependence give
\[
             v_j\cdot c_i=1-\delta_{ij}/p_i,\qquad \sum_i p_i c_i=0 .
\]
The second equation follows by testing against all $v_j$. Affine independence of the four $c_i$ follows by the same test on any zero-sum affine relation. They are unit vertices of a tetrahedron with origin interior. Every $p_i<1/2$ by strict triangle inequality in $\sum_{j\ne i}p_jc_j=-p_i c_i$; thus the single negative wall is strictly slack.

Conversely, for any nearby inscribed tetrahedron containing the origin, take $v_i$ from its opposite-face equations $v_i\cdot c_j=1$ for $j\ne i$. These three vertices are linearly independent, since the opposite face plane misses the origin. Its plane distance is strictly between zero and one. Set $\sin\beta_i=1/|v_i|$ and $u_i=v_i/|v_i|$. The same identities hold with its positive origin barycentric coordinates $p_i$. In particular
\[
            c_j=\sum_i p_i(1-c_i\cdot c_j)v_i.
\]
The weights sum to one, vanish at $j$ and are positive elsewhere; testing against each $c_k$ proves the equation. This certifies each triangular sign as an exact ghost. The three original quadrilaterals stay live under small perturbations by continuity, and $(++++)$ stays impossible.

\section{Three tight walls at a minimizing counterexample}\label{sec:part4}

Recall that the selected arrangement minimizes $\Phi$ over both poles and half-widths and, among such arrangements, has the fewest live pairs. The following assertion uses variations of the poles as well as the half-widths.
\begin{lemma}\label{lem:three}
Each live quadrilateral at the selected minimum has a unique angular certificate. Exactly three walls are tight, and their three coefficients are positive.
\end{lemma}
\begin{proof}
To vary the four triangular contact points while preserving their incidences, use the bilinear form $(u,t)\cdot(v,s)=u\cdot v-ts$ in $\mathbb R^3\times\mathbb R$. The four vectors $N_i=(\sec\beta_i\,u_i,\tan\beta_i)$ have square one; each annihilates exactly three of the four vertex null rays, namely $(c_j,1)$ for $j\ne i$ and has negative pairing with the remaining ray. For any unit $z\in\mathbb R^3$ transform the pair consisting of the spatial $z$ coordinate and the time coordinate by
\[
                 (X,t)\longmapsto(X\cosh v+t\sinh v,\ X\sinh v+t\cosh v),
\]
leaving perpendicular components unchanged. This preserves the stated bilinear form. Normalize each transformed null ray to time one. For sufficiently small $|v|$ the transformed vertices remain affinely independent, and the barycentric coordinates of the origin remain positive. Each transformed $N_i$ has positive time coordinate $\tan\beta_i(v)$. Its spatial part has length $\sec\beta_i(v)$ and points along the outward face normal, as the three zero pairings show. Thus this is an allowable two-sided variation preserving all four ghosts. Differentiating at zero gives
\[
 \dot\beta_i=\cos\beta_i\,u_i\cdot z,\qquad
 \dot u_i=\sin\beta_i\,[z-(u_i\cdot z)u_i].
\]

In a live quadrilateral use any angular certificate $\lambda$ with center $x$, radius $r$, signs $e_i$, and tight unit tangents $n_i$. Keep $a_i=\lambda_i/\cos(\beta_i+r)$ fixed. As for the Gram variation, an upper bound on the varying radius is given by the local root $R(v)$ of
\[
           \sum_i a_i\sin(\beta_i(v)+R(v))=\left|\sum_i a_i e_i u_i(v)\right|.
\]
At $v=0$ this is an equality at $R=r$ by radial balance; the derivative in $R$ is one. The normalized direction of the vector on the right is $x$. Differentiating gives $R'=\sum_i\lambda_i(e_i\,x\cdot\dot u_i/\cos(\beta_i+r)-\dot\beta_i)$. Substituting the two variations and using $e_i u_i=\sin(\beta_i+r)x+\cos(\beta_i+r)n_i$ reduces this to
\[
                   R'=-\sum_i\lambda_i e_i(\sin r\,x+\cos r\,n_i)\cdot z .
\]
The half-width sum plus these three smooth upper bounds touches $\Phi$ from above, so its derivative is zero at the minimum for every $z$ and every independent choice of the three certificates.

Change only one quadrilateral's certificate and subtract the two derivative identities. For the weight difference $d_i$ this gives $\sum e_i d_i=0$ along $x$ and $\sum e_i d_i n_i=0$ perpendicular to $x$, since $0<r<L$. Certificate normalization and balance give the same two equations without $e_i$. Hence within each two-element sign group the weight differences sum to zero and their weighted tangent sum vanishes. A nonzero difference requires the two tight, same-sign tangents to coincide. Both signed poles would then lie on the same meridian from $x$ at distances $L-\beta_i-r$ and $L-\beta_j-r$, so their separation would be $|\beta_i-\beta_j|$. This is excluded by pair merge-freeness. The certificate is unique.

A minimal certificate has exactly three positive weights and its tangent triangle contains zero in its interior. If a fourth wall were tight, one could give its tangent a sufficiently small positive weight $\epsilon$ and express $-\epsilon n_4/(1-\epsilon)$ by positive barycentric weights in the original triangle. This would give a second certificate. A degenerate tangent triangle already gives a certificate on at most two walls, excluded in Section~\ref{sec:part2}. Thus each quadrilateral has exactly three tight walls with positive weights and one strictly slack wall.
\end{proof}

\section{A narrowest wall is slack twice at the selected minimum}\label{sec:part5}

In each quadrilateral one side of the split consists of two tight walls. The other side contains one tight wall and one slack wall. We will show that a narrowest wall cannot be the only tight wall on its side. In two of the three splits, its side cannot be the fully tight pair either. This will identify the two inballs that keep their radii when we delete that wall.

\subsection*{Angles and the face Gram matrix}
Set $T_i=\tan\beta_i$, $U_i=\sec\beta_i\,u_i$, $H_{ij}=U_i\cdot U_j$, and $C=H-TT^T$. At the ghost center $c_l$ write $u_i=\sin\beta_i\,c_l+\cos\beta_i\,n_i$ for $i\ne l$. Hence $v_i=c_l+\cot(\beta_i)n_i$. Substitution in the representation of $c_l$ from Section~\ref{sec:part3} gives a strictly positive dependence among the three tangents. Independence of the poles excludes collinearity, so these tangents positively span the tangent plane. Thus $C_{ij}=n_i\cdot n_j$ for $i,j\ne l$; it is independent of the choice of $l$. Define $2\theta_{ij}=\pi-\angle(n_i,n_j)$. The three gaps between positively spanning tangents are all less than $\pi$ and sum to $2\pi$, so on every triple the three strictly positive $\theta$ sum to $L$. The four triple-sum equations imply $\theta_{ij}=\theta_{kl}$ for complementary pairs (add two equations and subtract the other two). Index the three perfect matchings by $A$; their angles $\theta_A$ sum to $L$. The diagonal of $C$ is one and for $ij$ in matching $A$ its entry is $2\sin^2\theta_A-1$.

Put $\kappa_A=\sin\theta_A$, $\tau=\kappa_1\kappa_2\kappa_3$, and $\ell_A=\tau/(\kappa_A^2+\tau)$. Since the angles sum to $L$, $\sum \kappa_A^2+2\tau=1$ (square $\kappa_3=\cos(\theta_1+\theta_2)$). Also $\sum\ell_A=1$: after multiplying by $\prod_A(\kappa_A^2+\tau)$, this reduces to $\prod_A \kappa_A^2=\tau^2\sum_A \kappa_A^2+2\tau^3$. Define $w_A=1-\ell_A$, so $0<w_A<1$, $\sum w_A=2$, and
\[
                D_A=\frac{\ell_A}{w_A}=\frac{\kappa_{A'}\kappa_{A''}}{\kappa_A}
\]
where $A'$ and $A''$ are the other two matchings.

Let $W$ have zero diagonal and entry $w_A$ on both pairs of matching $A$. Then
\[
                        W=-8\tau C^{-1},\qquad \gamma=WT>0,\qquad H\gamma=0 .
\]
Indeed the all-ones vector and the three mutually orthogonal sign columns of the two-versus-two splits diagonalize $C$, with eigenvalues $-4\tau$ and $4(\kappa_A^2+\tau)$ respectively, by taking row sums with those signs. The corresponding eigenvalues of $W$ are $2$ and $-2\ell_A$, proving the inverse identity. The spatial Gram $H$ is singular, so $Hk=0$ for some nonzero $k$. From $Ck=-T(T^Tk)$ and invertibility we get $T^Tk\ne0$ and $T^T C^{-1}T=-1$. This proves $H\gamma=0$, with positivity entrywise from $W,T$.

\subsection*{Restoring a supported wall}
Fix a quadrilateral of radius $r$ from split $A$. We claim that $T_i>D_A\tan r$ at every tight wall $i$. Orient the quadrilateral so the wall to be restored is negative, writing its index as $k$, the two positive indices as $a,b$, and its companion negative index as $o$. The ghost center $c_o$ exists whether or not wall $o$ is tight at this quadrilateral. Deleting $k$ must strictly increase the radius: otherwise the original optimum center is optimal for the reduced family and gives a certificate there, contradicting uniqueness of the original positive weight on $k$.

In the following calculation all three tangents $n_a,n_b,n_k$ are taken at the ghost center $c_o$, with the three poles oriented positively there. Positively spanning tangents give $-n_k=\rho_a n_a+\rho_b n_b$ with $\rho_a,\rho_b>0$. Dot with the unit bisector of $n_a,n_b$. The distances on their shorter arc from $-n_k$ to the endpoints are $2\theta_{ak},2\theta_{bk}$. Thus
\[
 \rho_a+\rho_b=\frac{\cos(\theta_{ak}-\theta_{bk})}{\sin\theta_A}
               =1+2D_A .
\]
Take a ball of trial radius $r'>r$ in the deleted cell, sufficiently close to $r$ that $\beta_k+r'<L$. For its center $x$ put $t=x\cdot c_o$, $p=x-t c_o$. Then $t\le\cos r'$ since $c_o$ lies on the positive $a$ boundary. For $i=a,b$ the positive inequalities give $n_i\cdot p\ge\sin r'+T_i(\cos r'-t)$. Hence
\[
 \begin{split}
 (-u_k)\cdot x\ \ge\ &\sin(r'-\beta_k)+2D_A\cos\beta_k\sin r'\\
 &+\cos\beta_k(\rho_a T_a+\rho_b T_b+T_k)(\cos r'-t).
 \end{split}
\]
If $T_k\le D_A\tan r$, the first two terms already reach $\sin(r'+\beta_k)$ by the sine difference formula. This would restore the trial ball to the four original walls. This proves the claim.

\subsection*{The strict multiplier inequality}
Orient a quadrilateral with full tight pair $a,b$ positive, lone tight wall $k$ negative and slack wall $o$ negative. Write $z=\tan r$, $h=D_A z$, $d_i^0=e_i(T_i+z)$, and $X=x/\cos r$ for its center $x$. The actual projections $d_i=U_i\cdot X$ equal $d_i^0$ on $a,b,k$ and satisfy $d_o<d_o^0$. Since $\sum \gamma_i U_i=0$, we have $E=\gamma\cdot d^0>0$ and $d_o=d_o^0-E/\gamma_o$. Write $w=w_A$. In $T^T W\operatorname{diag}(e)T$ products with opposite signs cancel. Using $We=-2\ell_A e$ in the term linear in $z$ gives
\[
 E=2w(T_aT_b-T_kT_o)-2\ell_A z(T_a+T_b-T_k-T_o).
\]
Since $\ell_A z=wh$, completing the two products gives
\[
 E=2w \Delta,\qquad \Delta=(T_a-h)(T_b-h)-(T_k-h)(T_o-h)>0.
\]

There are unique coefficients $\xi_i$ on the three tight independent poles giving $X=\sum \xi_i U_i$ with $\xi_o=0$. They have the prescribed strict signs by radial contact balance. In particular $\xi_k<0$. An explicit reconstruction is
\[
                8\tau \xi=-W d+\gamma\,(Wd)_o/\gamma_o .
\]
Indeed $HW=-8\tau I+T\gamma^T$ and $\gamma\cdot d=0$, so $H(-Wd)=8\tau d$. Adding a multiple of the null vector $\gamma$ sets the omitted coordinate to zero. Now $(Wd^0)_k=\gamma_k-2w(T_o-h)$ and $(Wd^0)_o=\gamma_o-2w(T_k-h)$ by direct summation. The correction to $d_o$ changes just one of these two expressions, since $W_{ko}=w$ and $W_{oo}=0$:
\[
 (Wd)_k=(Wd^0)_k-wE/\gamma_o,\qquad (Wd)_o=(Wd^0)_o .
\]
Substituting in the $k$-coordinate of the reconstruction yields
\[
  8\tau \gamma_o \xi_k=w\bigl[E+2\gamma_o(T_o-h)-2\gamma_k(T_k-h)\bigr].
\]
The left side is negative, since $\gamma_o>0$ and $\xi_k<0$. Rearranging yields
\[
                  \gamma_k(T_k-h)-\gamma_o(T_o-h)> E/2=w \Delta .                 \tag{2}\label{eq:multiplier}
\]

\begin{lemma}\label{lem:narrow}
At the selected minimum, a narrowest wall cannot be the lone tight wall on its side of a two-against-two split.
\end{lemma}
\begin{proof}
Suppose $k$ is a narrowest wall, and set $s_i=T_i-h$ for each wall $i$. Restoration gives $s_k>0$, so $s_a,s_b,s_o\ge s_k>0$. Let $p,w,q$ be the weights of the matchings $ak\mid bo$, $ab\mid ko$ and $bk\mid ao$, respectively. Each weight is less than the sum of the other two, since each is less than one and their sum is two. The row sums of $W$ give
\[
 \gamma_k=p s_a+q s_b+w s_o+2h,\qquad
 \gamma_o=q s_a+p s_b+w s_k+2h .
\]
Subtract the right-hand side of \eqref{eq:multiplier} from its left-hand side. The excess is
\[
 p(s_as_k-s_bs_o)+q(s_bs_k-s_as_o)
      +w(s_os_k-s_as_b)+2h(s_k-s_o).
\]
The last term is nonpositive. Among the three product differences, only the one pairing $s_k$ with the largest of $s_a,s_b,s_o$ can be positive. For example, take $s_a$ largest and suppose $P=s_as_k-s_bs_o>0$. Then
\[
 (s_as_o-s_bs_k)-P=(s_a+s_b)(s_o-s_k)\ge0,\qquad
 (s_as_b-s_os_k)-P=(s_a+s_o)(s_b-s_k)\ge0 .
\]
The excess is at most $(p-q-w)P<0$. Permuting the three remaining indices gives the other two orders, including ties. If all three product differences are nonpositive, so is the excess. This contradicts the strict inequality \eqref{eq:multiplier}.
\end{proof}

\subsection*{Deleting a narrowest zone}
Relabel the walls so that $T_1\ge T_2\ge T_3\ge T_4$, choosing any narrowest wall as wall~4 in a tie. In the matchings $43\mid12$ and $42\mid13$, the pair containing wall~4 is componentwise dominated by its opposite. If it were the full tight pair, its shifted factors would be positive by restoration and the opposite factors would be at least as large, contradicting $\Delta>0$. Thus the pair containing wall~4 contains the unique slack wall. By Lemma~\ref{lem:narrow}, wall~4 cannot be the only tight wall in its pair. It is therefore slack in both quadrilaterals.

Delete wall~4. Walls 1, 2 and 3 still certify zero clearance at $c_4$, so the all-positive triple sign has radius zero. Each of the three other projective triple signs contains exactly one live quadrilateral of the original family. Two retain their exact inradii by their supporting certificates omitting wall~4; the third increases by at most $\beta_4$ by the cut inequality, since its other child has zero radius. The three-zone functional after deletion is therefore at most the original $\Phi$. By Section~\ref{sec:selection} it is at least $L$, contradicting the selected violation. This proves Theorem~\ref{thm:main}. $\square$

\section{Discussion}
The two counts in Theorem~\ref{thm:main} enter the argument in different ways. Two complementary pairs force the active ball centers into a plane, where turning angle accounts for the full deficit in the widths. Four zones need not have a planar set of active centers. At a hypothetical minimizing four-zone counterexample, the four zero-clearance sign pairs determine an inscribed tetrahedron. Deletion then compares the minimizing configuration directly with a three-zone arrangement.

The circle case follows by arc lengths as in Section~\ref{sec:selection}. In higher dimensions the two conclusions of Theorem~\ref{thm:main} leave the following part of the survey conjecture \cite[\S2.3, Conjecture~2]{BL} open:
\begin{conjecture}
Let $n\ge5$ zones of half-widths $0<\beta_i\le\pi/2$ on $S^{d-1}$, $d\ge3$, leave $m\ge3$ antipodal pairs of components. If $r_k$ is the inradius of one component of pair $k$, then
\[
                 \sum_{i=1}^n\beta_i+\sum_{k=1}^m r_k\ge\pi/2.
\]
\end{conjecture}
Which parts of the deletion argument survive when the zero-clearance centers no longer form a tetrahedron? A different approach is suggested by the proof of Lemma~\ref{lem:opening}. Starting with three complementary pairs, after merging we have at most three pairs of active centers, so their span has dimension at most three. Can an estimate for the spherical facets of the ball intersection $K$ replace the planar turning-angle identity?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{9}
\bibitem{BL} K.~Bezdek and Z.~L\'angi, \emph{On separability in discrete geometry}, \href{https://arxiv.org/abs/2407.20169v2}{arXiv:2407.20169v2} (2024, revised 12 January 2025).
\bibitem{BS} K.~Bezdek and R.~Schneider, \emph{Covering large balls with convex sets in spherical space}, Beitr\"age Algebra Geom. \textbf{51} (2010), 229--235. \href{https://arxiv.org/abs/1110.4316}{arXiv:1110.4316}
\bibitem{FT} L.~Fejes T\'oth, \emph{Exploring a planet}, Amer. Math. Monthly \textbf{80} (1973), 1043--1044.
\bibitem{JP} Z.~Jiang and A.~Polyanskii, \emph{Proof of L\'aszl\'o Fejes T\'oth's zone conjecture}, Geom. Funct. Anal. \textbf{27} (2017), 1367--1377. \href{https://arxiv.org/abs/1703.10550}{arXiv:1703.10550}
\bibitem{P} A.~Polyanskii, \emph{A cap covering theorem}, \href{https://arxiv.org/abs/2006.02192v2}{arXiv:2006.02192v2} (1 March 2021). Numbering follows this preprint. Journal version, Combinatorica \textbf{41} (2021), 695--702.
\end{thebibliography}
\end{document}